\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An inequality for polynomials with separated real zeros}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\mesh}{\operatorname{mesh}}
\newcommand{\file}[1]{\texttt{#1}}

\title{An inequality for polynomials with separated real zeros}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $p$ be a real polynomial with only real zeros, any two of them at distance at least $M$, and let
$F_{\lambda,\delta}(p,x)=p(x-\lambda)p(x+\lambda)-p(x-\delta)p(x+\delta)$. In the first version of a preprint of 2012,
Br\"and\'en, Krasikov and Shapiro conjectured that $F_{\lambda+\gamma,\delta+\gamma}(p,x)\ge F_{\lambda,\delta}(p,x)$ for all
real $x$ if $0\le\lambda\le\delta$, $\gamma\ge0$ and $M\ge2(\lambda+\delta+\gamma)$. In the simplest case this says that
$p(x)^2-p(x-1)p(x+1)\le p(x-1)p(x+1)-p(x-2)p(x+2)$ if the distances are at least $4$. We prove the conjecture and show that the
bound for $M$ cannot be lowered for any $\lambda<\delta$ and $\gamma>0$. An equivalent form is that the function
$P(s)=p(x-s)p(x+s)$ satisfies $P'(u)\ge P'(v)$ for $0\le u\le v$ and $u+v\le M/2$. In particular, $P$ is concave for
$|s|\le M/4$, which means that $p(a)p''(b)+p''(a)p(b)\le2p'(a)p'(b)$ for $|a-b|\le M/2$. For $a=b$ this is the Laguerre
inequality. In the proof the zeros are moved towards $x$ until they form an arithmetic progression. Then $P$ is a cosine minus
a constant, times four gamma functions, and the claim follows because a quotient of two explicit series is monotone.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{An example}

The zeros of the polynomial $p(x)=x^3-16x$ are $-4$, $0$ and $4$. At $x=2$ we have
\[
  p(2)^2=576,\qquad p(1)p(3)=315,\qquad p(0)p(4)=0 .
\]
So the product $p(2-s)p(2+s)$ falls by $261$ between $s=0$ and $s=1$, and by $315$ between $s=1$ and $s=2$. We shall prove that
the second step is never smaller than the first one if the zeros are far enough from each other: if a real polynomial $p$ has only
real zeros, and any two of them have distance at least $4$, then
\begin{equation}\label{eq:simple}
  p(x)^2-p(x-1)p(x+1)\;\le\;p(x-1)p(x+1)-p(x-2)p(x+2)\qquad\text{for all real }x.
\end{equation}
For zeros that are closer together this can be wrong. The zeros of $p(x)=x^3-9x$ are $-3$, $0$ and $3$, and for $x=\frac32$ the
three products are $102.5\dots$, $30.0\dots$ and $49.7\dots$. The product first falls and then grows, so the left side of
\eqref{eq:simple} is positive and the right side is negative. Figure~\ref{fig:example} shows both cases.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.3cm,y=0.0072cm]
  \draw[->] (0,0) -- (2.45,0) node[right] {$s$};
  \draw[->] (0,0) -- (0,650) node[above] {$p(2-s)p(2+s)$};
  \draw[thick] plot[smooth] coordinates {(0.00,576.000) (0.10,572.964) (0.20,563.910) (0.30,548.996) (0.40,528.482) (0.50,502.734)
    (0.60,472.216) (0.70,437.487) (0.80,399.200) (0.90,358.097) (1.00,315.000) (1.10,270.809) (1.20,226.492) (1.30,183.082)
    (1.40,141.661) (1.50,103.359) (1.60,69.341) (1.70,40.795) (1.80,18.922) (1.90,4.927) (2.00,0.000)};
  \draw[dashed] (0,576) -- (1.12,576);
  \draw[dashed] (0,315) -- (2.12,315);
  \draw[<->] (1.08,576) -- (1.08,315) node[midway,right] {$261$};
  \draw[<->] (2.08,315) -- (2.08,0) node[midway,right] {$315$};
  \draw (1,8) -- (1,-8) node[below] {$1$};
  \draw (2,8) -- (2,-8) node[below] {$2$};
  \node[below] at (0,-8) {$0$};
  \node[below] at (1.15,-75) {$p(x)=x^3-16x$, $x=2$};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[x=2.3cm,y=0.0405cm]
  \draw[->] (0,0) -- (2.45,0) node[right] {$s$};
  \draw[->] (0,0) -- (0,115.6) node[above] {$p(\frac32-s)p(\frac32+s)$};
  \draw[thick] plot[smooth] coordinates {(0.00,102.516) (0.10,101.556) (0.20,98.708) (0.30,94.058) (0.40,87.755) (0.50,80.000)
    (0.60,71.049) (0.70,61.209) (0.80,50.831) (0.90,40.311) (1.00,30.078) (1.10,20.594) (1.20,12.341) (1.30,5.820) (1.40,1.538)
    (1.50,0.000) (1.60,1.700) (1.70,7.111) (1.80,16.672) (1.90,30.777) (2.00,49.766)};
  \draw[dashed] (0,102.516) -- (1.12,102.516);
  \draw[dashed] (0,30.078) -- (2.12,30.078);
  \draw[<->] (1.08,102.516) -- (1.08,30.078) node[midway,right] {$72.4$};
  \draw[<->] (2.08,30.078) -- (2.08,49.766) node[midway,right] {$-19.7$};
  \draw (1,1.4) -- (1,-1.4) node[below] {$1$};
  \draw (2,1.4) -- (2,-1.4) node[below] {$2$};
  \node[below] at (0,-1.4) {$0$};
  \node[below] at (1.15,-13.3) {$p(x)=x^3-9x$, $x=\frac32$};
\end{tikzpicture}
\caption{The product $p(x-s)p(x+s)$ for zeros at distance $4$ (left) and $3$ (right). The numbers at the arrows are the two sides
of \eqref{eq:simple}.}
\label{fig:example}
\end{figure}

\subsection{The conjecture}

We call a real polynomial \emph{hyperbolic} if it is not identically zero and has only real zeros. Its \emph{mesh}, written
$\mesh(p)$, is the smallest distance between two of its zeros, counted with multiplicity. So the mesh is $0$ if there is a multiple
zero, and it is $\infty$ if the degree is at most $1$. For real numbers $\lambda$ and $\delta$ let
\[
  F_{\lambda,\delta}(p,x)=p(x-\lambda)p(x+\lambda)-p(x-\delta)p(x+\delta).
\]

\begin{conjecture}[Br\"and\'en, Krasikov and Shapiro {\cite[Section 5, Conjecture 3]{BKS1}}]\label{conj}
Let $\lambda,\delta,\gamma\ge0$ with $\lambda\le\delta$, and let $p$ be a hyperbolic polynomial with
$\mesh(p)\ge2(\lambda+\delta+\gamma)$. Then $F_{\lambda+\gamma,\delta+\gamma}(p,x)\ge F_{\lambda,\delta}(p,x)$ for all real $x$.
\end{conjecture}

The inequality \eqref{eq:simple} is the case $\lambda=0$, $\delta=\gamma=1$, which is written out in \cite{BKS1} as well. The
conjecture is in the first version of the preprint, of April 2012. There it is meant to extend Theorem 6, which says that
$F_{\lambda,\delta}(p,x)\ge0$ if $0\le\lambda<\delta$ and $\mesh(p)^2\ge2(\lambda^2+\delta^2)$. The second version of June 2013
and the printed article \cite{BKS} contain neither the theorem nor the conjecture. The authors' comment on the second version says that the material on
generalized Laguerre inequalities was removed. We found no later work on the conjecture.

The classical Laguerre inequality says that $p'(x)^2-p(x)p''(x)\ge0$ for every hyperbolic polynomial $p$ and all real $x$. That it can be
sharpened if the distances of the zeros are known is an older idea. Dilcher and Stolarsky \cite{DS} proved in 1991 that all zeros
of $p'^2-pp''$ have an imaginary part of absolute value at least $\frac{\sqrt3}4\mesh(p)$ (quoted from the review in zbMATH).
Krasikov \cite{Kr} found a family of discrete analogues. The first one is $p(x)^2\ge p(x-1)p(x+1)$ for $\mesh(p)\ge\sqrt2$, and in
general
\[
  \sum_{j=-m}^m(-1)^j\,\frac{p(x-j)p(x+j)}{(m-j)!\,(m+j)!}\ge0\qquad\text{if }\mesh(p)\ge\sqrt{4-\tfrac6{m+2}} .
\]
Other discrete analogues are due to Chasse and Csordas \cite{CC}. The main subject of \cite{BKS} is another one, the linear
difference operators that preserve the set of hyperbolic polynomials with mesh at least $1$. The printed article has three other
conjectures. The second and the third were proved by Leake and Ryder \cite{LR}. The first one was disproved as stated, and
proved for sequences with infinitely many nonzero terms, by Long \cite{Lo} in December 2026.

\subsection{The results}

\begin{theorem}\label{thm:main}
Conjecture~\ref{conj} is true. The inequality is strict if $p$ is not constant, $\lambda<\delta$ and $\gamma>0$.
\end{theorem}

In the remaining cases both sides are equal. The bound for the mesh is the best possible one for all $\lambda<\delta$ and
$\gamma>0$:

\begin{theorem}\label{thm:sharp}
Let $0\le\lambda<\delta$ and $\gamma>0$, and let $\lambda+\delta+\gamma\le M<2(\lambda+\delta+\gamma)$. Then for every real $x$
there is a hyperbolic polynomial $p$ with $\mesh(p)=M$ and $F_{\lambda+\gamma,\delta+\gamma}(p,x)<F_{\lambda,\delta}(p,x)$.
\end{theorem}

Theorem~\ref{thm:main} follows from a statement about the derivative of the function $s\mapsto p(x-s)p(x+s)$.

\begin{theorem}\label{thm:derivative}
Let $p$ be a hyperbolic polynomial and $0<M\le\mesh(p)$, let $x$ be a real number, and let $P(s)=p(x-s)p(x+s)$. Then
\begin{equation}\label{eq:derivative}
  P'(u)\ge P'(v)\qquad\text{whenever }0\le u\le v\text{ and }u+v\le\tfrac M2 .
\end{equation}
If $p$ is not constant, the inequality is strict for $0<u<v$.
\end{theorem}

The function $P$ is even, so $P'(0)=0$. With $v\le\frac M4$ in \eqref{eq:derivative} we see that $P'$ is non-increasing on
$[0,\frac M4]$, and then also on $[-\frac M4,\frac M4]$. With $u=0$ we get $P'(v)\le0$ for $v\le\frac M2$. The second derivative of
$P$ is $p''(x-s)p(x+s)-2p'(x-s)p'(x+s)+p(x-s)p''(x+s)$. This gives the following extension of the Laguerre inequality, which is the
case $a=b$.

\begin{corollary}\label{cor:concave}
Let $p$, $M$, $x$ and $P$ be as in Theorem~\ref{thm:derivative}. Then $P$ is concave on $[-\frac M4,\frac M4]$ and non-increasing on
$[0,\frac M2]$. In other words, for all real $a$ and $b$ with $|a-b|\le\frac M2$ we have
\begin{equation}\label{eq:twopoint}
  p(a)p''(b)+p''(a)p(b)\le2\,p'(a)p'(b).
\end{equation}
\end{corollary}

The number $\frac M2$ in this corollary cannot be replaced by a larger multiple of $M$, see Section~\ref{sec:sharp}.

\subsection{The idea of the proof}

For fixed $x$ the product $P(s)$ is, up to a positive factor, the product of $y^2-s^2$ over the distances $y$ of the zeros from $x$,
so it is linear in every $y^2$. By induction on the number of zeros, the difference $P'(u)-P'(v)$ can only get smaller if one zero is
moved towards $x$ and the other zeros stay where they are. Hence we can push the zeros together until they form an arithmetic
progression with difference $M$ that has $x$ in its convex hull. For such zeros $P(s)$ is the function $\cos(2\pi s/M)$ minus a
constant, multiplied by four gamma functions. The limit case of infinitely many zeros is the cosine alone, for which equality holds
if $u+v=\frac M2$, and for finitely many zeros the gamma functions help, because they are increasing in $s$ and a quotient of two
explicit series is monotone.

\section{From derivatives to differences}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:derivative}]
If $\gamma=0$, or $\lambda=\delta$, or $p$ is constant, both sides of the inequality are equal. In all other cases let
$M=2(\lambda+\delta+\gamma)$, $\varepsilon=\delta-\lambda>0$ and $m=\min(\gamma,\varepsilon)>0$. By the definition of $F$,
\begin{align}
  F_{\lambda+\gamma,\delta+\gamma}(p,x)-F_{\lambda,\delta}(p,x)
  &=P(\lambda+\gamma)+P(\lambda+\varepsilon)-P(\lambda)-P(\lambda+\gamma+\varepsilon)\notag\\
  &=\int_0^m\bigl(P'(\lambda+r)-P'(\lambda+\gamma+\varepsilon-r)\bigr)\,dr. \label{eq:integral}
\end{align}
For the last equation note that $\{\lambda+\gamma,\lambda+\varepsilon\}$ consists of $\lambda+m$ and
$\lambda+\gamma+\varepsilon-m$. Let $0<r<m$, $u=\lambda+r$ and $v=\lambda+\gamma+\varepsilon-r$. Then $0<u<v$, because
$2r<2m\le\gamma+\varepsilon$, and $u+v=2\lambda+\gamma+\varepsilon=\lambda+\delta+\gamma=\frac M2$. By Theorem~\ref{thm:derivative}
the integrand is positive.
\end{proof}

Conversely, Theorem~\ref{thm:main} gives \eqref{eq:derivative} back. For $u\le v$ and small $\gamma>0$ it says that
$P(u+\gamma)-P(u)\ge P(v+\gamma)-P(v)$ if $2(u+v+\gamma)\le\mesh(p)$. Divide by $\gamma$ and let $\gamma\to0$.

\section{Moving the zeros}\label{sec:move}

In this section we reduce Theorem~\ref{thm:derivative} to zeros in arithmetic progression. For a finite set $X$ of real numbers let
\[
  P_X(s)=\prod_{y\in X}(y^2-s^2),\qquad P_\emptyset=1.
\]
We call $X$ \emph{separated} if any two of its elements have distance at least $1$.

\begin{proposition}\label{prop:sets}
Let $0\le u<v$ and $u+v=\frac12$. Then $P_X'(u)\ge P_X'(v)$ for every separated set $X$. If $u>0$ and $X$ is not empty, the inequality
is strict.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:derivative} from Proposition~\ref{prop:sets}]
For $u=v$ and for constant $p$ there is nothing to prove. Let $0\le u<v$ and $u+v\le\frac M2$. The number $M_0=2(u+v)$ satisfies
$0<M_0\le M\le\mesh(p)$. Let $n\ge1$ be the degree of $p$ and $c$ its leading coefficient, and let $X$ be the set of the numbers
$(z-x)/M_0$, where $z$ runs through the zeros of $p$. The zeros are simple, since $\mesh(p)>0$. So $X$ has $n$ elements, and it is separated. We have
\[
  P(M_0s)=c^2\prod_z(x-M_0s-z)(x+M_0s-z)=c^2\prod_z\bigl((z-x)^2-M_0^2s^2\bigr)=c^2M_0^{2n}P_X(s).
\]
Hence the claim for $P$, $u$ and $v$ is the claim for $P_X$, $u/M_0$ and $v/M_0$, and $u/M_0+v/M_0=\frac12$.
\end{proof}

From now on let $u$ and $v$ be fixed, $0\le u<v$, $u+v=\frac12$, and let $\Lambda(f)=f'(u)-f'(v)$ for polynomials $f$. This is a
linear functional, and $\Lambda(1)=0$. The next section contains the proof of the following special case.

\begin{lemma}\label{lem:consecutive}
Let $n\ge1$ be an integer and $q$ a real number with $q\le0\le q+n-1$, and let $Y=\{q,q+1,\dots,q+n-1\}$. Then
$\Lambda(P_Y)\ge0$, and $\Lambda(P_Y)>0$ if $u>0$.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:sets} from Lemma~\ref{lem:consecutive}]
We use induction on the number $n$ of elements of $X$. For $n=0$ we have $\Lambda(P_X)=\Lambda(1)=0$. Let $n\ge1$, and suppose that
$\Lambda(P_Z)\ge0$ for all separated sets $Z$ with $n-1$ elements. Then the following holds.
\begin{equation}\label{eq:replace}
\begin{gathered}
  \text{Let $y\in X$ and $|y^*|\le|y|$, and let $X^*=(X\setminus\{y\})\cup\{y^*\}$ be a separated set}\\
  \text{with $n$ elements again. Then $\Lambda(P_{X^*})\le\Lambda(P_X)$.}
\end{gathered}
\end{equation}
Indeed, with $Z=X\setminus\{y\}$ we have $P_X=(y^2-s^2)P_Z$ and $P_{X^*}=(y^{*2}-s^2)P_Z$, and so
$\Lambda(P_X)-\Lambda(P_{X^*})=(y^2-y^{*2})\,\Lambda(P_Z)\ge0$.

Let $x_1<x_2<\dots<x_n$ be the elements of $X$, and let $x_m$ be one with the smallest absolute value. Since $P_X=P_{-X}$, we may
assume that $x_m\ge0$. If $m>1$, then $x_{m-1}<0$, because otherwise $|x_{m-1}|<|x_m|$, and hence $x_{m-1}\le-x_m$. We now change $X$
in three steps. We keep the names of the points, and all replacements are of the kind \eqref{eq:replace}.

\emph{Step 1.} If $m=1$, or if $m>1$ and $x_m\ge1$, we replace $x_m$ by $0$. The points to the right of $x_m$ are at least
$x_m+1\ge1$, and for $m>1$ the points to the left are at most $-x_m\le-1$. So the new set is separated. After this step we have
$0\le x_m<1$, and $x_m=0$ if $m=1$.

\emph{Step 2.} We replace $x_{m+1},x_{m+2},\dots,x_n$, one after the other, by $x_m+1,x_m+2,\dots,x_m+n-m$. When it is the turn of
$x_{m+i}$, this point is at least $x_m+i>0$, the point to the left of it has already been moved to $x_m+i-1$, and the point to the right of it, if there is one, is
at least $x_m+i+1$.

\emph{Step 3.} In the same way we replace $x_{m-1},x_{m-2},\dots,x_1$, one after the other, by $x_m-1,x_m-2,\dots,x_m-(m-1)$. Here
$x_{m-i}\le x_m-i<0$, so $|x_m-i|\le|x_{m-i}|$.

The result is the set $Y=\{q,q+1,\dots,q+n-1\}$ with $q=x_m-(m-1)$. We have $q\le0$, because $x_m=0$ if $m=1$ and $x_m<1$ if $m>1$,
and $q+n-1=x_m+n-m\ge0$. By \eqref{eq:replace}, $\Lambda(P_X)\ge\Lambda(P_Y)$, and the claim follows from
Lemma~\ref{lem:consecutive}.
\end{proof}

\begin{remark}\label{rem:functional}
The reduction uses only that $\Lambda$ is linear and that $\Lambda(1)\ge0$. So for every linear functional $\Lambda$ on the real
polynomials with $\Lambda(1)\ge0$, the inequality $\Lambda(P_X)\ge0$ holds for all separated sets $X$ if and only if it holds for the
sets $Y$ in Lemma~\ref{lem:consecutive}.
\end{remark}

\section{Zeros in arithmetic progression}\label{sec:progression}

In this section we prove Lemma~\ref{lem:consecutive}. Let $A=q+n$ and $B=1-q$. Then $A\ge1$ and $B\ge1$. For $|s|<1$ let
\[
  G(s)=\Gamma(A+s)\,\Gamma(A-s)\,\Gamma(B+s)\,\Gamma(B-s).
\]

\subsection*{A formula for the product}
We claim that
\begin{equation}\label{eq:gamma}
  2\pi^2P_Y(s)=(\cos2\pi s-\kappa)\,G(s),\qquad\kappa=\cos2\pi q,\quad|s|<1.
\end{equation}
By the functional equation of the gamma function,
\[
  P_Y(s)=\prod_{k=0}^{n-1}(q+k+s)(q+k-s)=\frac{\Gamma(A+s)\,\Gamma(A-s)}{\Gamma(q+s)\,\Gamma(q-s)},
\]
and $1/\Gamma(q\pm s)=\pi^{-1}\sin(\pi(q\pm s))\,\Gamma(B\mp s)$ by the reflection formula. The product of the two sines is
$\frac12(\cos2\pi s-\cos2\pi q)$. This proves \eqref{eq:gamma}. If $q+s$ or $q-s$ is a pole of the gamma function, read
$1/\Gamma$ as $0$.

\subsection*{Two series}
For $c\ge\frac12$ and $0\le x<\frac14$ let
\[
  f(c,x)=\sum_{j=0}^\infty\frac1{(c+j)^2-x}.
\]
From $\Gamma'/\Gamma(c+s)-\Gamma'/\Gamma(c-s)=\sum_{j\ge0}\bigl(\frac1{c+j-s}-\frac1{c+j+s}\bigr)$ we get
\begin{equation}\label{eq:logG}
  L(s):=\frac{G'(s)}{G(s)}=\sum_{j=0}^\infty\Bigl(\frac{2s}{(A+j)^2-s^2}+\frac{2s}{(B+j)^2-s^2}\Bigr)
  =2s\bigl(f(A,s^2)+f(B,s^2)\bigr)\qquad(0\le s<\tfrac12).
\end{equation}
The first sum also gives $L(s)$ for $s=\frac12$. All its terms are $0$ for $s=0$, positive for $s>0$, and increasing in $s$. Hence
on $[0,\frac12]$ the function $G$ is positive and strictly increasing, and $G'=GL$ is non-negative and strictly increasing as
well. The partial fractions of the tangent are
\begin{equation}\label{eq:tan}
  \pi\tan\pi s=\sum_{j=0}^\infty\frac{2s}{(j+\frac12)^2-s^2}=2s\,f(\tfrac12,s^2)\qquad(0\le s<\tfrac12).
\end{equation}

\begin{lemma}\label{lem:quotient}
Let $c>\frac12$. Then $\rho_c(x)=f(c,x)/f(\frac12,x)$ satisfies $0<\rho_c(x)<1$ and is strictly decreasing on $[0,\frac14)$.
\end{lemma}

\begin{proof}
Let $a_j=1/((\frac12+j)^2-x)$, $b_j=1/((c+j)^2-x)$ and $r_j=b_j/a_j$ for $j\ge0$. Then $0<b_j<a_j$, which gives $0<\rho_c<1$ and
$0<r_j<1$. The numbers $a_j$ decrease with $j$. The numbers $r_j$ increase with $j$: with $e=c-\frac12>0$ and $t=c+j$ we have
\[
  1-r_j=\frac{(c+j)^2-(\frac12+j)^2}{(c+j)^2-x}=\frac{e(2t-e)}{t^2-x},\qquad
  \frac{\partial}{\partial t}\,\frac{2t-e}{t^2-x}=-\frac{2\,(t(t-e)+x)}{(t^2-x)^2}<0,
\]
because $t>e$ and $x\ge0$. The derivatives of $a_j$ and $b_j$ with respect to $x$ are $a_j^2$ and $b_j^2$, and the series may be
differentiated term by term. So $\rho_c'(x)$ has the sign of
\begin{align*}
  \sum_jb_j^2\sum_ia_i-\sum_jb_j\sum_ia_i^2
  &=\sum_jr_j^2a_j^2\sum_ia_i-\sum_jr_ja_j\sum_ia_i^2\\
  &<\sum_{i,j}\bigl(r_ja_j^2a_i-r_ja_ja_i^2\bigr)=\frac12\sum_{i,j}a_ia_j(r_j-r_i)(a_j-a_i)\le0. \qedhere
\end{align*}
\end{proof}

For $0<s<\frac12$ let $K(s)=2\pi G(s)-\cot(\pi s)\,G'(s)$. By \eqref{eq:logG} and \eqref{eq:tan},
\[
  K(s)=G(s)\Bigl(2\pi-\frac{\pi L(s)}{\pi\tan\pi s}\Bigr)=\pi\,G(s)\bigl(2-\rho_A(s^2)-\rho_B(s^2)\bigr).
\]
Both factors on the right are positive and strictly increasing, by Lemma~\ref{lem:quotient} with $c=A$ and $c=B$. Hence $K$ is
strictly increasing on $(0,\frac12)$.

\subsection*{The end of the proof}
Let $\Phi(s)=2\pi^2P_Y(s)$. By \eqref{eq:gamma}, $\Phi'(s)=-2\pi\sin(2\pi s)\,G(s)+(\cos2\pi s-\kappa)\,G'(s)$. Since
$u=\frac12-v$, we have $\sin2\pi u=\sin2\pi v$ and $\cos2\pi u=-\cos2\pi v$. This gives
\begin{align*}
  \Phi'(u)-\Phi'(v)
  &=2\pi\sin(2\pi v)\,\bigl(G(v)-G(u)\bigr)-\cos(2\pi v)\,\bigl(G'(u)+G'(v)\bigr)+\kappa\,\bigl(G'(v)-G'(u)\bigr)\\
  &\ge2\pi\sin(2\pi v)\,\bigl(G(v)-G(u)\bigr)-(1+\cos2\pi v)\,G'(v)+(1-\cos2\pi v)\,G'(u),
\end{align*}
because $\kappa\ge-1$ and $G'(v)\ge G'(u)$. If $u=0$ and $v=\frac12$, the last line is $2G'(0)=0$. If $u>0$, then $v<\frac12$, and we
use $1+\cos2\pi v=\sin(2\pi v)\cot(\pi v)$ and $1-\cos2\pi v=\sin(2\pi v)\tan(\pi v)=\sin(2\pi v)\cot(\pi u)$. The last line becomes
\[
  \sin(2\pi v)\,\bigl(K(v)-K(u)\bigr),
\]
which is positive because $0<u<v<\frac12$. This proves Lemma~\ref{lem:consecutive}, and with it Theorems~\ref{thm:main}
and~\ref{thm:derivative}. For $u=0$ and $v=\frac12$ equality is possible: the set $Y=\{-\frac12,\frac12\}$ has
$P_Y(s)=(\frac14-s^2)^2$ and $P_Y'(0)=P_Y'(\frac12)=0$.

\section{The bound for the mesh}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Let $S(x)=\sin(\pi x/M)$. From $S(x-s)S(x+s)=S(x)^2-S(s)^2$ one gets
\begin{equation}\label{eq:sine}
  F_{\lambda+\gamma,\delta+\gamma}(S,x)-F_{\lambda,\delta}(S,x)
  =2\cos\frac{\pi(\lambda+\delta+\gamma)}M\,\sin\frac{\pi\gamma}M\,\sin\frac{\pi(\delta-\lambda)}M ,
\end{equation}
as in \cite{BKS1}. The first factor is negative, because $\frac\pi2<\pi(\lambda+\delta+\gamma)/M\le\pi$. The other two are positive,
because $\delta>0$ and $\gamma>0$ and so $0<\gamma<M$ and $0<\delta-\lambda<M$. Now let
\[
  p_N(x)=\frac{\pi x}M\prod_{k=1}^N\Bigl(1-\frac{x^2}{k^2M^2}\Bigr).
\]
These are hyperbolic polynomials with mesh $M$, and for $N\to\infty$ they converge to $S$, uniformly on compact subsets of the complex plane. So for every given
$x$ the polynomial $p_N$ has the required property if $N$ is large.
\end{proof}

For $M=2(\lambda+\delta+\gamma)$ the difference \eqref{eq:sine} is $0$ for every $x$. So the sine is an extremal function of infinite
degree, as Br\"and\'en, Krasikov and Shapiro suspected. The same polynomials show that the bound $\frac M2$ in \eqref{eq:derivative}
and in Corollary~\ref{cor:concave} is the best possible one: for $p=S$ we have $P(s)=S(x)^2-\frac12+\frac12\cos(2\pi s/M)$, and the
second derivative of this function is positive for $\frac M4<|s|<\frac{3M}4$.

For small degrees a smaller mesh is enough. Table~\ref{tab:critical} shows this for the inequality \eqref{eq:simple}
and for $n$ equally spaced zeros. For $n=2$ and zeros at distance $d$ the difference of the right and the left side of
\eqref{eq:simple} is smallest in the middle between the zeros, where it is $d^2-14$. So the critical distance is $\sqrt{14}$. The other
numbers were found numerically. For large $n$ they are close to $4-\frac2{\pi n}$, which is what \eqref{eq:gamma} gives to first order.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccc}
\toprule
number $n$ of zeros & $2$ & $3$ & $4$ & $5$ & $10$ & $20$ & $50$ & $100$\\
\midrule
critical distance & $3.7417$ & $3.7946$ & $3.8534$ & $3.8759$ & $3.9380$ & $3.9685$ & $3.9873$ & $3.9936$\\
$4-2/(\pi n)$ & $3.6817$ & $3.7878$ & $3.8408$ & $3.8727$ & $3.9363$ & $3.9682$ & $3.9873$ & $3.9936$\\
\bottomrule
\end{tabular}
\caption{For $n$ equally spaced zeros at a distance below the critical one, \eqref{eq:simple} fails for some $x$.}
\label{tab:critical}
\end{table}

\section{Limits}

\subsection*{The Laguerre inequality}
For small $s$ we have $P(s)=p(x)^2-s^2\bigl(p'(x)^2-p(x)p''(x)\bigr)+O(s^4)$. If we replace $\lambda,\delta,\gamma$ by
$\varepsilon\lambda,\varepsilon\delta,\varepsilon\gamma$ and let $\varepsilon\to0$, we therefore get
\[
  F_{\varepsilon(\lambda+\gamma),\varepsilon(\delta+\gamma)}(p,x)-F_{\varepsilon\lambda,\varepsilon\delta}(p,x)
  =2\varepsilon^2\gamma(\delta-\lambda)\bigl(p'(x)^2-p(x)p''(x)\bigr)+O(\varepsilon^4).
\]
If the zeros of $p$ are simple, the condition on the mesh is satisfied for all small $\varepsilon$. So in the limit
Theorem~\ref{thm:main} becomes the Laguerre inequality, first for simple zeros and then, by continuity, for all hyperbolic
polynomials. The Laguerre inequality says that $P$ is concave at $s=0$. Corollary~\ref{cor:concave} says how far the concavity
reaches if we know the mesh: up to $|s|=\frac14\mesh(p)$. When two zeros of $p$ come close to each other, nothing but $s=0$ is left.

\subsection*{Entire functions}
Let $g$ be a real entire function that is not identically zero and is the limit, uniformly on compact subsets of the complex plane, of functions
$e^{\beta_kx}p_k(x)$ with real $\beta_k$ and hyperbolic polynomials $p_k$ with $\mesh(p_k)\ge M$. The factor $e^{\beta x}$ only multiplies
$P$ by the constant $e^{2\beta x}$. So the inequalities of Theorems~\ref{thm:main} and~\ref{thm:derivative} and of
Corollary~\ref{cor:concave} hold for $g$ too, in general without strictness. Golitsyna \cite{Go} described the limits of the
polynomials with mesh at least $M$. Besides the sine an example is $1/\Gamma(x)=\lim_{N\to\infty}N^{-x}x(x+1)\cdots(x+N)/N!$, with $M=1$.
So for every real $x$ the function $s\mapsto1/(\Gamma(x-s)\Gamma(x+s))$ is concave for $|s|\le\frac14$.

\section{Programs}

Two programs accompany this paper. They are written in Python, need no other packages, share no code, and run for less than a minute.
The proofs do not use them. The program \file{verify.py} computes with whole numbers and fractions. It tests Theorem~\ref{thm:main},
with strictness, for all polynomials with at most four zeros in a small range and for random ones with up to $20$ zeros, and
Theorem~\ref{thm:derivative} and Corollary~\ref{cor:concave} for random ones. It carries out the replacements of
Section~\ref{sec:move} and checks after every one of them that the set is separated and that $\Lambda$ has not increased. It also
finds polynomials for Theorem~\ref{thm:sharp} and confirms Table~\ref{tab:critical} up to an error of $10^{-4}$. The program
\file{second\_check.py} works with the gamma function in floating point. It tests \eqref{eq:gamma}, \eqref{eq:logG} and
\eqref{eq:tan}, Lemma~\ref{lem:quotient}, the monotonicity of $K$, the inequality at the end of Section~\ref{sec:progression},
formula \eqref{eq:sine} and the example of the gamma function.

\section{Open questions}

The Laguerre inequality is the first one of a sequence. For a hyperbolic polynomial $p$ one has
$P(s)=\sum_{m\ge0}(-1)^mL_m(x)s^{2m}$ with $L_m(x)\ge0$ for all $m$. These are the generalized Laguerre inequalities, see
\cite{CV,Pa}. In other words, $(-1)^mP^{(2m)}(0)\ge0$ for all $m$. For $m=1$ Corollary~\ref{cor:concave} extends this from $s=0$ to
$|s|\le\frac14\mesh(p)$. Is it true for every $m\ge1$ that
\[
  (-1)^mP^{(2m)}(s)\ge0\qquad\text{for }|s|\le\tfrac14\mesh(p)\,?
\]
For the sine there is equality for $|s|=\frac14\mesh(p)$ and all $m$. By Remark~\ref{rem:functional} it would be enough to consider zeros
in arithmetic progression. A test with $1.7$ million random polynomials with at most ten zeros gave no counterexample for $m\le5$.

For given $\lambda$, $\delta$, $\gamma$ and $n$, what is the smallest number $M_n$ such that the inequality in Conjecture~\ref{conj} holds for all
hyperbolic polynomials of degree $n$ with mesh at least $M_n$? For \eqref{eq:simple} the numbers in
Table~\ref{tab:critical} are lower bounds for $M_n$. Are they equal to it?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}